\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=26mm,right=26mm,top=24mm,bottom=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\F}{\mathbb F}
\newcommand{\TW}{\mathrm{TW}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\allowdisplaybreaks[1]
\author{Bernardo Quintero\\[-1pt]\small\href{mailto:bernardo.quintero@gmail.com}{bernardo.quintero@gmail.com}}
\date{}
\newcommand{\Mom}{\mathcal M}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\ms}{\boldsymbol\omega}
\hypersetup{pdftitle={Fourteen-cycles in the Terlep--Williford graphs},
 pdfauthor={Bernardo Quintero},
 pdfsubject={A direct proof by moments of plane polygons},
 pdfkeywords={Terlep--Williford graphs, even cycles, girth, finite fields, polygon moments}}
\title{\bfseries Fourteen-cycles in the\\Terlep--Williford graphs}
\begin{document}
\maketitle
\vspace{-2.2em}
\begin{abstract}
Terlep and Williford constructed dense graphs without fourteen-cycles.
Their proof used a computer calculation. We give a direct proof over
every field of characteristic different from two and three, answering
a question of Lazebnik, Sun and Wang. A fourteen-cycle would project
to a plane heptagon whose signed area and first and second moments
all vanish. We prove that such a heptagon must have three consecutive
collinear vertices, which incidence forbids. Over finite fields we
determine exactly when a fourteen-cycle occurs, find the girth
and count the twelve-cycles through each edge. The same moments
also determine the connected components.
\end{abstract}

\section{Introduction}

A graph can have many twelve-cycles and no fourteen-cycle at all.
The graphs of Terlep and Williford \cite{TW} give an example in
which the shorter cycles pass through every edge. These graphs
have two classes of $q^8$ vertices and $q^9$ edges. For infinitely
many $q$, Terlep and Williford obtained the lower bound
\[
                 \ex(n,C_{14})\ge (n/2)^{9/8},
                 \qquad n=2q^8,
\]
where $\ex(n,C_{14})$ is the maximum number of edges in an
$n$-vertex graph containing no fourteen-cycle.

Why is the fourteen-cycle missing? According to Lazebnik and
Wang~\cite[Section~4.7, pp.~22--23]{LW}, the original proof used a
Gr\"obner basis computation in Magma over the algebraic numbers,
followed by a transfer to finite fields via the Lefschetz principle.
Lazebnik, Sun and Wang~\cite[Section~5.4, p.~121, Problem~6]{LSW}
asked for a direct argument.
\begin{quote}
“Provide a computer-free proof of the fact that $\TW(q)$ graphs
contain no $14$-cycles for infinitely many $q$.”
\end{quote}
Lazebnik and Wang~\cite[Section~4.7, p.~23, Problem~24]{LW}
ask the same question. In both formulations $q$ ranges over
prime powers without a stated restriction on its characteristic.
We give a proof for every characteristic other than two and three
and determine what happens in those two characteristics.

\subsection{The graph and the results}

Let $k$ be a field. We use the seven equations in
\cite[Section~4.7, p.~22]{LW}. In the bipartite graph $\TW(k)$ the
points and the lines are two copies of $k^8$. A point
$(x,y,a,b,c,d,e,f)$ is incident with a line
$(m,L,M,N,J,K,R,T)$ precisely when
\begin{equation}\label{eq:inc}
\begin{gathered}
 y+L=xm,\qquad a+M=xL,\qquad b+N=xM,\qquad c+J=xN,\\
 d+K=yM-2aL+bm,\qquad e+R=xK+yN-3bL+2cm,\\
 f+T=2yK-3dL+em.
\end{gathered}
\end{equation}
For a fixed line, the abscissa $x$ determines the point.
For a fixed point, the slope $m$ determines the line. In
particular $\TW(q)=\TW(\F_q)$ is $q$-regular. All graphs are
simple. We count cycles up to rotation and reversal.

A closed walk is \emph{cyclically nonbacktracking} if it never
immediately retraces an edge, including at the join of its last
and first steps. The main result concerns even these walks.

\begin{theorem}\label{thm:main}
If $k$ is a field of characteristic different from two and three,
then $\TW(k)$ has no cyclically nonbacktracking closed walk of
length fourteen.
\end{theorem}

Theorem~\ref{thm:main} recovers the exponent of Terlep and
Williford for every prime power of characteristic at least five.
The restriction on the field is necessary, with one small exception.

\begin{theorem}\label{thm:iff}
For a prime power $q$ of characteristic $p$, the graph $\TW(q)$
contains a fourteen-cycle if and only if $p\in\{2,3\}$ and $q>2$.
\end{theorem}

Both surveys report twelve-cycles for $q=5,7$ and suggest girth
twelve in general~\cite[p.~120]{LSW}, \cite[p.~23]{LW}.
The latter states that “$\TW(q)$ also have no cycles of length less
than $12$”, without restricting $q$. The assertion holds for odd
$q$. Over every field of characteristic two the four points
$(0,0),(1,0),(0,1),(1,1)$ in this order lift to an eight-cycle,
as we show in Section~\ref{sec:small}.

\begin{theorem}\label{thm:girth}
The girth of $\TW(q)$ is twelve for odd $q$ and eight for even $q$.
\end{theorem}

A twelve-cycle projects to a hexagon. Its possible shapes
depend on which of the six moment conditions survive in the field.

\begin{theorem}\label{thm:count}
Let $q$ be a power of the prime $p$. Every edge of $\TW(q)$ lies
on exactly $N_{12}(q)$ twelve-cycles, where
\[
 N_{12}(q)=(q-1)^2
 \begin{cases}
  q^2-7q+16 &\text{if }p\ge5,\\
  2q^2-11q+18 &\text{if }p=3,\\
  (q-2)(q^3-7q^2+36q-54) &\text{if }p=2.
 \end{cases}
\]
The total number of twelve-cycles is $q^9N_{12}(q)/12$.
\end{theorem}

The last three closing conditions carry the coefficients $2,2,6$.
Each vanishing coefficient leaves a polynomial coordinate constant
along every walk. For $q<5$ there are further constraints.

\begin{theorem}\label{thm:components}
Let $q$ be a power of the prime $p$ and let $z_p$ be the number
of zero entries of $(2,2,6)$ in $\F_q$. The number of connected
components of $\TW(q)$ is
\[
                        q^{z_p+\max\{0,5-q\}}.
\]
In particular $\TW(q)$ is connected exactly when $p\ge5$.
\end{theorem}

\paragraph{Idea and plan of the proof.}
The first two coordinates of a point give a vertex in the plane.
The other six record what happens along a path. Section~\ref{sec:mom}
shows that returning to the starting point forces six sums over
the projected polygon to vanish when $2,3\ne0$. This condition
survives every affine change of axes. We can therefore make a short diagonal
vertical, even at the cost of making some sides vertical.
Section~\ref{sec:poly} uses this diagonal to constrain the
abscissae. Sections~\ref{sec:repeat} and~\ref{sec:generic} rule
out the two possible types of heptagon.
Section~\ref{sec:small} treats shorter walks and the exceptional
characteristics. Section~\ref{sec:count} classifies and counts the
hexagons that lift to twelve-cycles. In Section~\ref{sec:components}
we use triangles to determine how far a walk can move while its
projection returns to its starting point.

\section{What the last six coordinates measure}\label{sec:mom}

Read the points of a cyclically nonbacktracking walk of length
$2n$ in order. Their projections form a polygon $P_0,\ldots,P_{n-1}$
with $P_i=(x_i,y_i)$ and indices taken modulo $n$. Consecutive
abscissae differ, since they specify distinct points on the same
line. Consecutive sides have different slopes, since the lines
through their common point are distinct. In particular every
three consecutive vertices are noncollinear. We call such a
polygon \emph{proper}. We allow self-intersections and repeated
nonconsecutive vertices.

For an oriented side from $P=(X,Y)$ to $Q=(U,V)$ put
$W=XV-UY$. Define the vector
\begin{equation}\label{eq:side}
 \ms(P,Q)= W
 \begin{pmatrix}
  1\\ X+U\\ X^2+XU+U^2\\ Y+V\\
  2XY+XV+UY+2UV\\ Y^2+YV+V^2
 \end{pmatrix},
 \qquad
 \begin{pmatrix} A\\ B\\ C\\ E\\ G\\ H\end{pmatrix}
   =\sum_{i=0}^{n-1}\ms(P_i,P_{i+1}).
\end{equation}
Over the reals these six sums are multiples of the signed
area and the moments of orders one and two. One can see this by
adding the oriented triangles $0P_iP_{i+1}$. Over an arbitrary
field we take \eqref{eq:side} as the definition of the moments.

\begin{lemma}\label{lem:lift}
A proper plane polygon with no vertical sides lifts to a closed
walk of $\TW(k)$ if and only if
\[
                      A=B=C=2E=2G=6H=0.
\]
For each choice of a point over the initial
vertex there is then exactly one lift, and it is cyclically
nonbacktracking.
\end{lemma}

\begin{proof}
We look for coordinates whose changes depend only on the two
ends of the projected side. For instance, along a fixed line,
the change in $a$ equals $(U-X)L=XV-UY$. Multiplying by $x$
and adding $b$ cancels the next line coordinate $M$.
Continuing in this way gives the column
\[
 \Psi(x,y,a,b,c,d,e,f)=
 \begin{pmatrix}
 a\\ xa+b\\ x^2a+xb+c\\ 2ay+d\\
 4axy+2by+dx+e\\ 6ay^2+3dy+f
 \end{pmatrix}.
\]
At fixed $(x,y)$ this is a triangular change of the remaining
six coordinates with diagonal entries one. On a line we have
\begin{equation}\label{eq:difference}
              \Delta\Psi=\operatorname{diag}(1,1,1,2,2,6)\,\ms(P,Q).
\end{equation}
To verify the last three entries, substitute
$y=xm-L$, $a=xL-M$, $b=xM-N$ and $c=xN-J$ in \eqref{eq:inc}.
The coordinates $d,e,f$ are affine functions of $x$, with
coefficients of $x$ given by
\[
 d'=2(mM-L^2),\qquad e'=K+3(mN-LM),\qquad f'=2mK-3d'L+e'm.
\]
Taking the difference at $U$ and $X$ gives the last three
entries in \eqref{eq:difference}, with $W=(U-X)L$.
These identities use only integer coefficients.

Given a starting point, each successive slope determines the next
line and the next abscissa determines the next point. On returning
to the original plane vertex, the point closes up precisely when
the increments of $\Psi$ sum to zero. By \eqref{eq:difference}
this is precisely the stated condition.
Properness and the absence of vertical sides exclude backtracking.
\end{proof}

The advantage of \eqref{eq:side} is that we can now change axes
without regard to the original slopes.

\begin{lemma}\label{lem:affine}
Simultaneous vanishing of the six moments is preserved by affine
maps of the plane and by reversal of the polygon, over any field.
\end{lemma}

\begin{proof}
A cyclic shift merely reindexes the sums. Reversal negates them
and reverses the sign of each turn. A linear change of axes
multiplies each turn by its determinant, so an invertible affine
change preserves properness. To handle the moments it helps to
encode the last five entries by a linear form $\ell$. Write
$h_j(X,U)=\sum_{i=0}^j X^i U^{j-i}$, with $h_{-1}=0$. For
$j=0,1,2$, form the sums
\[
       \Mom_j(\ell)=\sum_{PQ} W\,h_j(\ell(P),\ell(Q)).
\]
With $\ell(x,y)=a x+b y$, these are $A$, $aB+bE$ and
$a^2 C+abG+b^2 H$. Thus all three sums vanish for every $\ell$
exactly when the six moments vanish. Testing $x,y,x+y$ suffices.
Adding a constant to $\ell$ merely adds lower-order sums, by
expansion of $h_j$.

A linear change of coordinates multiplies $W$ by its determinant
and replaces $\ell$ by another linear form. A translation adds
to $W$ a term $l(Q)-l(P)$ for a linear form $l$. Put
$X'=\ell(P)$ and $U'=\ell(Q)$. The identity
\begin{align*}
 (l(Q)-l(P))h_j(X',U')
   &=l(Q)(U')^j-l(P)(X')^j\\
   &\quad+\big(X'l(Q)-U'l(P)\big)h_{j-1}(X',U')
\end{align*}
finishes the proof. The first two terms telescope, and
$X'l(Q)-U'l(P)$ is a scalar multiple of $W$.
\end{proof}

The obstruction we need is now entirely planar. In particular it
is still valid in characteristic three.

\begin{theorem}\label{thm:plane}
Over a field of characteristic different from two, no proper
heptagon has all six moments equal to zero.
\end{theorem}

Together with Lemma~\ref{lem:lift}, this proves
Theorem~\ref{thm:main}. We prove Theorem~\ref{thm:plane} next.

\section{A short diagonal and a polynomial of degree one}\label{sec:poly}

Let a proper polygon with six or seven vertices have all six
moments zero. By an affine change of axes we may put
\begin{equation}\label{eq:triangle}
                P_0=(0,0),\qquad P_1=(1,0),\qquad P_2=(0,1).
\end{equation}
The choice of the diagonal $P_0P_2$ is deliberate. The two
ends have equal abscissae, yet no side contains both indices.
This forces a root of the polynomial below.

Write $P(T)=\prod_{i=0}^{n-1}(T-x_i)$. For a side with endpoints
$(X,Y),(U,V)$ use the rational function
\[
       D(T)=\sum_{\text{sides}}\frac{V-Y}{(T-X)(T-U)}.
\]
We treat $T$ as an indeterminate. In the product $P(T)D(T)$
each summand cancels just the two factors indexed by its endpoints,
including multiplicities.

\begin{lemma}\label{lem:poly}
Under \eqref{eq:triangle}, if $A=B=C=0$, then $P(T)D(T)$ is
zero for a hexagon and is $\lambda T$ for a heptagon. In the
heptagon case, writing $(x_3,x_4,x_5,x_6)=(u,z,d,v)$, one has
\[
                      \lambda=(1-u)(1-z)(1-d)(1-v).
\]
\end{lemma}

\begin{proof}
Telescoping the terms $V/(T-U)-Y/(T-X)$ gives
\[
                   T D(T)=\sum_{\text{sides}}\frac{W}{(T-X)(T-U)} .
\]
On the right the coefficients of $T^{-2},T^{-3},T^{-4}$ in the
expansion at infinity are precisely $A,B,C$. Thus $D(T)$ starts
in degree at most $-6$, and the polynomial $P(T)D(T)$ has degree
at most $n-6$. Every term of the polynomial is divisible by $T$,
since each side misses at least one of the indices $0,2$.
For $n=7$, evaluation at $T=1$ gives the formula for $\lambda$.
Only the sides through vertex $1$ can contribute, and the first
of them has zero increment in $y$.
\end{proof}

We use two elementary ways of reading $D$. An abscissa occurring
just once gives a simple pole. Its residue is the incoming slope
minus the outgoing slope, which is nonzero by properness.
A unique vertical side at a given abscissa gives a double pole
there, since its change in ordinate is nonzero and no other term
can cancel the double pole. These observations also apply when
other vertices of the polygon have the same projection as one
another.

\section{When the numerator vanishes}\label{sec:repeat}

Assume that the characteristic is different from two. Consider
first a heptagon with $D=0$. Each abscissa occurs at least twice,
and every abscissa supporting a vertical side supports at least
two. On the other hand, properness forbids three consecutive
equal abscissae.

There cannot be just two abscissae. The runs of the two values
would alternate, each run having size one or two. With seven
vertices there are either two or three runs of each value.
With two runs each, the value occurring three times supports
exactly one vertical side. With three runs each, the value
occurring four times does so.

There are therefore three values, of multiplicities $3,2,2$.
Since two vertical sides at the same abscissa would require at
least four occurrences, no side is vertical. Rename the triple
value $0$ and the double values $1,z$ by an affine change of $x$.
Here $z\ne0,1$. The gaps between the zeros contain one, one and
two entries. The double gap contains both $1$ and $z$, leaving
one of each for the two single gaps. Up to rotation, reversal and
interchange of the double values, the only possibilities are
\begin{equation}\label{eq:words}
       (0,1,0,1,z,0,z),\qquad (0,1,0,z,0,1,z).
\end{equation}

For each vertex let its \emph{jump} be the outgoing slope minus
the incoming slope. None is zero. Partial fractions in $D=0$
show that the jumps at each abscissa sum to zero, a property
unchanged by the renaming above. In the two cases of
\eqref{eq:words} the jumps are therefore of the form
\[
     (a,c,b,-c,f,-a-b,-f),\qquad
     (a,c,b,f,-a-b,-c,-f),
\]
respectively. Translate and shear vertically to make the first
ordinate and the incoming slope there both zero. For jumps
$b_i$ the ordinates are now given by
$y_j=\sum_{i<j}b_i(x_j-x_i)$.

In the first case the ordinates are
$(0,a,-c,a+b,(a+b)z,-fz,0)$. Substituting them in the moments
gives
\[
                  G-2zE=-2bc(z-1)\ne0.
\]
In the second case the ordinates are
\[
          (0,a,-c,(a+b)z+c(z-1),-c-fz,f(1-z),0).
\]
Here $G-2zE=2c(z-1)(a-f(z-1)^2)$, so vanishing forces
$a=f(z-1)^2$. With this substitution the two remaining sums
satisfy the identity
\[
       H-(bz+cz-2c+fz^3-2fz^2)E=bcfz^2.
\]
It follows by collecting the terms of \eqref{eq:side} in $b$.
The right hand side is nonzero, again a contradiction.

\section{When the numerator is nonzero}\label{sec:generic}

We now have $P(T)D(T)=\lambda T$ with $\lambda\ne0$.
Write the abscissae as $(0,1,0,u,z,d,v)$. Every nonzero value
that occurs is a pole of order equal to its multiplicity.
A pole has order at most two, and a double pole requires a
vertical side. Thus a nonzero abscissa occurs once or twice
consecutively. Zero occurs twice or three times. In the latter
case two of its occurrences must be consecutive.

In particular $z,d\ne0$, since neither position is next to
the zeros at $0,2$. At least one of $u,v$ is nonzero. Reversing
the order around vertex $1$ if necessary, we may take $v\ne0$.
The restrictions on repeated abscissae, together with the formula
for $\lambda$, give
\begin{equation}\label{eq:units}
 \begin{gathered}
       dvz(u-d)(u-v)(z-v)\ne0,\\
       (u-1)(v-1)(z-1)(d-1)\ne0.
 \end{gathered}
\end{equation}
We do not need $u\ne0$, or even that consecutive abscissae differ.

Keeping $x$ fixed, choose the ordinate by an affine change so
that $y_0=0$, $y_2=1$ and $y_6=0$. This is possible because
$P_0,P_2$ are distinct and $v\ne0$. Our coordinates are now
\begin{equation}\label{eq:normal}
\begin{pmatrix}x_i\\y_i\end{pmatrix}_{i=0}^6
  =\begin{pmatrix}0&1&0&u&z&d&v\\0&h&1&r&s&t&0\end{pmatrix}.
\end{equation}
The turns at vertices $0$ and $2$ are nonzero, so
\begin{equation}\label{eq:turns}
                       vh\ne0,\qquad 1-u-r+uh\ne0 .
\end{equation}

The first three moments are linear in the ordinates and determine
$r,s,t$. Among the remaining moments, $G-2E$ eliminates $h$.
We first use this combination to show that $d+z=1$.
With that relation in hand, $E=0$ determines $h$, and $H$ factors
as a nonzero multiple of the product of the two turns in
\eqref{eq:turns}.

\subsection{A relation among the abscissae}

For the differences that occur in the calculation, put
\[
      \delta=u-d,\qquad \sigma=u-v,\qquad \tau=z-v .
\]
Write $\kappa=d+z-1$ and $\gamma=-(d-1)(z-1)/v$.
With $(r,s,t)=(u-1)(R,S,T)$, the linear system $A=B=C=0$
becomes
\begin{equation}\label{eq:linear}
       dzR=\gamma-\kappa,\qquad
       \sigma\tau T=\gamma,\qquad
       \delta S=1+zR-\tau T .
\end{equation}
Here is a way to check the reduction. The column of $y_i$
in $A,B,C$, for three successive abscissae
$(a,b,c)=(x_{i-1},x_i,x_{i+1})$, is
\[
        (a-c)\big(1,\ a+b+c,\ a^2+b^2+c^2+ab+ac+bc\big)^{\mathsf T}.
\]
The columns for $r,s,t$ have determinant $dvz\delta\sigma\tau$,
and the right hand side is $(u-1,u^2-1,u^3-1)^{\mathsf T}$.
Substitution of \eqref{eq:linear} in these three rows verifies
the unique solution.

The key cancellation is
\begin{equation}\label{eq:key}
       \delta\sigma\,\frac{G-2E}{2(u-1)^2}
          =-\frac{\gamma v(v-1)^2}{dz\tau}\,\kappa .
\end{equation}
We detail the factorization so that no polynomial elimination
algorithm is needed. Write $J=(G-2E)/(2(u-1)^2)$ and put
$f(a)=a(a-1)$. The two sides through vertex $1$ make the
dependence on $h$ cancel. The remaining expansion gives
\begin{align*}
 2J={}&-1-2uR-z(2u+z-2)R^2+\delta(u+d+2z-2)S^2\\
      &+\tau(z+v+2d-2)T^2
          +2(f(u)-f(z))RS+2(f(z)-f(d))ST.
\end{align*}
Put $c=1+zR$. Replace $\delta S$ by $c-\tau T$, and use
$dzR=\gamma-\kappa$. The coefficients of $1,T,T^2$ in
$\delta J$ are then, in order,
\[
 \begin{aligned}
 &\kappa(1+R)+\gamma R(u+z-1),\\
 &-\tau(u+z-1)(1+uR)+(v-d)\kappa c,\\
 &\sigma\tau\kappa .
 \end{aligned}
\]
Multiplying by $\sigma$ and using $\sigma\tau T=\gamma$ yields
\[
 \delta\sigma J
 =\kappa\sigma(1+R)-\gamma(u+z-1)(1+vR)
       +\frac{\gamma\kappa}{\tau}\big((v-d)c+\gamma\big).
\]
The first equation in \eqref{eq:linear}, together with the
definitions of $\gamma$ and $\kappa$, gives
\[
 dz(1+R)=\gamma(1-v),\quad
 dz(1+vR)=\kappa(1-v),\quad
 (v-d)c+\gamma=(v-1)(1-z)/d.
\]
Factoring out $\gamma\kappa(1-v)/(dz\tau)$ now leaves
$-(v+z-1)(z-v)-z(1-z)=-v(1-v)$, proving \eqref{eq:key}.
Since $G=E=0$ and all other factors on the right of
\eqref{eq:key} are nonzero, we conclude that
\begin{equation}\label{eq:sum}
                              d+z=1 .
\end{equation}

\subsection{The last moment}

We show that under \eqref{eq:linear}, \eqref{eq:sum} and $E=0$,
\begin{equation}\label{eq:final}
                  (u-1)(v-1)H= v h(1-u-r+uh).
\end{equation}
The first equation of \eqref{eq:linear} now gives
$r=(1-u)/v\ne0$. Put $i=s/r$, $j=t/r$ and
$\eta=(1-j)/\delta$. The remaining linear equations give
\begin{equation}\label{eq:ratios}
 i=\tau\eta,\qquad \sigma\tau j=zd,\qquad
 i+j=1+(1-u-v)\eta .
\end{equation}
To see the last equality, use $j=1-\delta\eta$ and
$\tau-\delta=1-u-v$.

Substitute $s=ir$, $t=jr$ into $E,H$ and use both $1-u=vr$
and $\delta i=\tau(1-j)$ before collecting powers of $r$.
This gives
\[
         E=h-\sigma r+r^2 e,\qquad
         H=h^2+h-\sigma r-u r^2+r^3 g,
\]
where
\begin{align*}
 e&=-z+\tau j^2+i\big(\sigma+(v-d)j\big),\\
 g&=-z+\tau j^3+i^2\big(\sigma+(v-d)j\big)
                       +i\big(u-z+(z-d)j^2\big).
\end{align*}
The useful combinations are
\begin{equation}\label{eq:eg}
       e+v=-i(v-d+\sigma j)=v(v-1)\eta,\qquad
       g=e+(i+j)(e+v).
\end{equation}
To check both cancellations, set $D=\delta i-\tau(1-j)$,
which vanishes by \eqref{eq:ratios}. After replacing $d$ by $1-z$,
the two remainders are
\[
 \begin{aligned}
 e+v+i(v-d+\sigma j)&=(1+j)D,\\
 g-e-(i+j)(e+v)&=-jD.
 \end{aligned}
\]
Finally $i=\tau\eta$ and $\sigma\tau j=zd$ give
$-i(v-d+\sigma j)=-\eta((v-d)\tau+zd)=v(v-1)\eta$.

From $E=0$ and \eqref{eq:eg} we obtain
\[
 h=-r(v-1)(1+vr\eta),\qquad
 1-u-r+uh=v(v-1)r^2(1-u\eta).
\]
In $H$ eliminate $h-\sigma r$ using $E=0$. Then
\[
 \frac{H}{r^2}=\left(\frac{h}{r}\right)^2-u+(r-1)e+r(i+j)(e+v).
\]
The right hand side is now quadratic in $\eta$. Substituting
$e=v(v-1)\eta-v$ and $i+j=1+(1-u-v)\eta$ gives, since $vr=1-u$,
\[
 \frac{H}{r^2v(v-1)}
 =1+(1-2u)\eta-u(1-u)\eta^2
 =(1+vr\eta)(1-u\eta).
\]
The two factors are precisely those in the expressions for $h$ and
$1-u-r+uh$ above. This proves \eqref{eq:final}. Its right hand side is nonzero by
\eqref{eq:turns}, contrary to $H=0$.
This completes the proof of Theorem~\ref{thm:plane}.

\section{Shorter walks and small characteristics}\label{sec:small}

We return to the incidence equations. This time we follow lines
and record changes of slope. The calculation works in every
characteristic, including the two in which \eqref{eq:difference}
loses information.

\subsection{The first possible cycle}

Suppose a walk moves from a line through its point of abscissa
$x$ to the line of slope $m+b$ through that point. By subtraction
in \eqref{eq:inc}, the increments in the first five line coordinates
and in the sixth are
\begin{equation}\label{eq:diff}
 \begin{aligned}
   \Delta(m,L,M,N,J)&=b(1,x,x^2,x^3,x^4),\\
   \Delta K&=b(x^3m-3x^2L+3xM-N).
 \end{aligned}
\end{equation}
In a cyclically nonbacktracking closed walk all slope changes
$b_i$ are nonzero and adjacent abscissae differ, also across the join.

\begin{lemma}\label{lem:girth}
The graph $\TW(k)$ has no cycles of lengths four, six or ten.
In characteristic different from two it has no eight-cycle either.
\end{lemma}

\begin{proof}
If there are at most five distinct abscissae, summing the first
line of \eqref{eq:diff} and inverting the Vandermonde matrix
shows that the increments at each abscissa sum to zero.
Every abscissa therefore occurs at least twice. With two or
three steps from line to line this is impossible. With five steps
there are at most two abscissae, which cannot alternate around
an odd cycle.

With four steps the only possibility has abscissae $(x,y,x,y)$
and increments $(a,b,-a,-b)$. A preceding step at $x$ with
increment $a$ changes the expression in parentheses in the
second line of \eqref{eq:diff}, evaluated at $y$, by $a(y-x)^3$.
Thus the net change in $K$ is $2ab(y-x)^3$, nonzero outside
characteristic two.
\end{proof}

If a cyclically nonbacktracking closed walk repeats a vertex
before it ends, the two arcs between repetitions each contain a
cycle. Within either arc take a shortest segment with equal
endpoints. It has length at least three, since an immediate
reversal is forbidden. Thus any such closed walk shorter than
twice the girth is a cycle.

We can now prove Theorem~\ref{thm:girth} by giving the shortest
cycles explicitly. In characteristic two take the quadrilateral
\[
                       (0,0),(1,0),(0,1),(1,1).
\]
The first three moments are zero in the field, and the other
three conditions in Lemma~\ref{lem:lift} disappear. In every
other characteristic take the hexagon
\[
               (0,0),(1,0),(0,1),(1,1),(0,-1),(1,2).
\]
Its six moments vanish by substitution. In either polygon the
abscissae alternate and successive vertices in each column have
distinct ordinates. Thus the polygon is proper with no vertical
side. Its lift is a cycle by Lemma~\ref{lem:girth} and the
preceding observation. This proves Theorem~\ref{thm:girth}.
For $q=2$ every vertex has degree two and every edge lies on an
eight-cycle by the transitivity proved in Section~\ref{sec:action}.
The $2\cdot2^8$ vertices therefore form $64$ disjoint eight-cycles.

\subsection{A family of fourteen-cycles}

Suppose $q>2$. The following walk closes precisely in the two
exceptional characteristics. Take $\theta\in\F_q\setminus\{0,1\}$
and write $a=(\theta-1)^2$ and $c=\theta^2(\theta-1)$.
Starting at the zero line, take the abscissae and slope changes
\begin{equation}\label{eq:exception}
\begin{aligned}
 (x_i)&=(0,1,0,\theta,0,1,\theta),\\
 (b_i)&=(a,c,-\theta a,1,(\theta-1)^3,-c,-1).
\end{aligned}
\end{equation}
Every change is nonzero and consecutive abscissae are distinct.

After six steps the line is
\[
        (1,\theta,\theta^2,\theta^3,\theta^4,0,0,6\theta^5(\theta-1)^3).
\]
The seventh step leaves only the last coordinate, unchanged.
For a direct check, at each step write the current point as
$(x,y,A_0,B_0,C_0,d,e,f)$. After updating the first five
coordinates by \eqref{eq:diff}, use
\[
 \begin{aligned}
 \Delta K &= y\Delta M-2A_0\Delta L+B_0b_i,\\
 \Delta R &= x\Delta K+y\Delta N-3B_0\Delta L+2C_0b_i,\\
 \Delta T &= 2y\Delta K-3d\Delta L+eb_i .
 \end{aligned}
\]
The intermediate values are given in Table~\ref{tab:small}.
All entries are polynomials over the integers.

\begin{table}[htb]
\centering
\caption{Last three line coordinates in \eqref{eq:exception}.
For $D=\theta^2(\theta-1)^3$, multiply the displayed entries by
$D,D,2D$, respectively, before reducing in the field.}\label{tab:small}
\smallskip
\begin{tabular}{crrl}
\toprule
Step & Factor of $K$ & Factor of $R$ & Factor of $T$\\
\midrule
1&0&0&$0$\\
2&1&2&$(\theta-1)^2$\\
3&$\theta+1$&$2(\theta+1)$&$-(\theta-1)(\theta^3-2\theta^2+\theta+1)$\\
4&$\theta$&$2\theta$&$-(\theta^4-5\theta^3+5\theta^2-4\theta+1)$\\
5&$-(\theta-1)$&$-2(\theta-1)(\theta+1)$&$3\theta^3+\theta^2-2\theta+1$\\
6&0&0&$3\theta^3$\\
7&0&0&$3\theta^3$\\
\bottomrule
\end{tabular}
\end{table}

In characteristic two or three the walk closes, and it is a cycle
since $14<2\cdot8$. Over $\F_2$ two abscissae cannot alternate for
seven steps around a cycle. Theorem~\ref{thm:main} excludes all
other characteristics, proving Theorem~\ref{thm:iff}.

\section{Twelve-cycles}\label{sec:count}

A proper hexagon with no vertical side that passes the test of
Lemma~\ref{lem:lift} lifts to a cycle, since $12$ is less than
twice the girth. In odd characteristic the six vertices of such
a hexagon must alternate between two parallel lines. We first
prove this geometric fact, then count the possible lifts.
In even characteristic the test reduces to a linear system.

\subsection{Why two parallel lines occur}

Suppose that the characteristic is odd and $A=B=E=0$. The
second moments define a quadratic form on linear functions
$\ell(x,y)=a x+b y$ with matrix
\[
              \mathcal Q=
                 \begin{pmatrix} C&G/2\\G/2&H\end{pmatrix}.
\]
By the proof of Lemma~\ref{lem:affine}, a translation leaves
this matrix unchanged. An invertible linear map acts by
congruence and multiplication by its determinant. Thus the rank
does not depend on our choice of coordinates. Lemma~\ref{lem:lift}
gives rank zero for $p\ge5$ and rank at most one for $p=3$.

\begin{lemma}\label{lem:parallel}
Let a proper hexagon over a field of characteristic different
from two satisfy $A=B=E=0$ and $\det\mathcal Q=0$. The three
even vertices lie on a line and the three odd vertices lie on a
distinct parallel line.
\end{lemma}

\begin{proof}
Suppose instead that the even vertices form a triangle.
Make them $(0,0),(1,0),(0,1)$, in that order, and write the
intervening odd vertices as $(a,b),(c,d),(e,f)$. The equations
for the three lower moments are
\[
 \begin{aligned}
 0 &= c+d-b-e,\\
 0 &=-b(a+1)+d(1+c)+c^2-e^2,\\
 0 &=-b^2+d^2+c(d+1)-e(1+f).
 \end{aligned}
\]
Set $S=b+e-1$ and $\rho=c-e$. Properness gives $beS\ne0$,
since no odd vertex lies on the line through its two neighbours
and $c+d=b+e$. Solving in turn for $d,a,f$ gives
\[
 P_1=(e+\rho S/b,b),\qquad
 P_3=(e+\rho,b-\rho),\qquad P_5=(e,b-\rho S/e).
\]
Here $\rho\ne0$, since otherwise the three odd vertices coincide.
In these coordinates the second moments are easy to evaluate.
Only four sides contribute, with successive cross products
$-b,d,c,-e$. Substitution in \eqref{eq:side} gives
\[
 \mathcal Q=-\rho^2 S
    \begin{pmatrix}(e-1)/b&1\\1&(b-1)/e\end{pmatrix},
 \qquad
 \det\mathcal Q=-\frac{\rho^4 S^3}{be}\ne0,
\]
a contradiction.

We may therefore put $P_{2i}=(r_i,0)$ and
$P_{2i+1}=(a_i,b_i)$ for $i$ modulo three.
The differences $\delta_i=r_i-r_{i+1}$ are nonzero by properness.
By telescoping and by $A=E=0$,
\[
             \sum_i\delta_i=\sum_i\delta_i b_i
                      =\sum_i\delta_i b_i^2=0.
\]
Grouping equal $b_i$ and applying the Vandermonde determinant
shows that no value can occur just once. Thus all three $b_i$
are equal, and properness makes their common value nonzero.
\end{proof}

\subsection{Counting in odd characteristic}\label{sec:odd}

We first normalize the polygon to classify its shape. In rank
one we will have to recover which original axes permit a lift.
Write $O=P_0$, $U=P_1-P_0$ and $V=P_2-P_0$. In the affine
coordinates with origin $O$ and basis $U,V$, the lemma gives
\begin{equation}\label{eq:columns}
       x=(0,1,0,1,0,1),\qquad y=(0,0,1,r,h,t).
\end{equation}
Here $h\ne0,1$ and $r\ne0$. In these coordinates
\[
    A=B=C=0,\qquad G=2E,\qquad E=(h-1)r-ht.
\]
Since the first moments vanish in every coordinate system, we
have $t=(h-1)r/h$. The three ordinates in each column are now
distinct, so every such choice gives a proper hexagon.
Its last moment is
\[
                       H=r(h-1)(h+r)/h.
\]

\paragraph{Rank zero.}
All six moments vanish precisely when $r=-h$. In the original
coordinates the vertices are therefore
\begin{equation}\label{eq:hex}
          O+(0,\ U,\ V,\ U-hV,\ hV,\ U+(1-h)V).
\end{equation}
Here $O$ is added to each entry. The first three vertices determine
the origin and basis, and the fifth determines $h$.

We still have to exclude vertical sides. Write $U_x,V_x$ for
the first coordinates of $U,V$. If $V_x=0$, there are $q-1$
choices of $V$ and $q(q-1)$ choices of $U$, all admissible.
If $V_x\ne0$, consecutive differences in \eqref{eq:hex} give
the condition
\[
 U_x/V_x\notin S_h,\qquad S_h=\{0,1,h+1,2h,2h-1,h-1\}.
\]
There are $q(q-1)$ choices of $V$, then $q-|S_h|$ choices of
$U_x$ and $q-1$ of $U_y$. Thus the total number of bases and
parameters is
\[
                      q(q-1)^2\sum_{h\ne0,1}(q+1-|S_h|).
\]
Comparing the six expressions, a coincidence requires
$h\in\{-1,2,1/2\}$. For $p\ge5$ these are three distinct
parameters, each with $|S_h|=4$. For $p=3$ they coincide at
$-1$, where $S_h=\{0,1\}$. Hence the sum is
\[
             \begin{cases}
               q^2-7q+16 &\text{if }p\ge5,\\
               q^2-7q+14 &\text{if }p=3 .
             \end{cases}
\]

\paragraph{Rank one.}
This case occurs only for $p=3$. The kernel of $\mathcal Q$
is spanned by the original $x$-coordinate, since $C=G=0$ and
$H\ne0$. In \eqref{eq:columns} the kernel is spanned by the
linear part of the new abscissa, for the same reason. The two
linear forms are therefore proportional. In particular the two
columns must be vertical in the original plane. Conversely, when
$V_x=0$, every choice in \eqref{eq:columns} with $r\ne-h$
and $t=(h-1)r/h$ gives a lift. Indeed all sides are nonvertical,
the lower moments vanish and the original abscissa lies in the
kernel. There are $q(q-1)^2$ choices of basis and $q-2$ choices
each of $h$ and $r$. This adds $(q-2)^2$ to the sum for $p=3$.

The kernel condition in rank one explains why we cannot use
arbitrary changes of axes to count lifts in characteristic three.
For instance, take $y=(0,0,1,2,2,1)$ in \eqref{eq:columns}. The
first five moments vanish and $H=1$. Over $\F_9$, choose
$c\notin\F_3$. Replacing $x$ by $x+cy$ leaves every side
nonvertical, since the old abscissa changes by $\pm1$ along each
side and all ordinates lie in $\F_3$. Yet the new value of $C$ is
$C+cG+c^2H=c^2\ne0$, so this hexagon no longer lifts.

Each choice of basis and parameters admits $q^2$ origins and
$q^6$ initial points above each origin. This counts a cycle
twelve times, once for each of its six starting points and each
direction. We have proved the total in Theorem~\ref{thm:count}
for odd $q$.

\subsection{Twelve-cycles in the Wenger graph}\label{sec:wenger}

The first four equations of \eqref{eq:inc} define the Wenger graph
$W_4(q)$ on two copies of $\F_q^5$, in the convention of
\cite[Section~4.4.1]{LW}. Forgetting the last three coordinates
gives a $q^3$-sheeted covering of $W_4(q)$ in every characteristic.
Indeed, the slope parametrizes the neighbors of a point and the
abscissa parametrizes the neighbors of a line, both before and
after projection.

When $p=2$, the last three entries of $\Psi$ are $d$, $dx+e$ and
$dy+f$. They are constant along each line by \eqref{eq:difference}.
Fixing their three values selects one lift of every point of
$W_4(q)$ by triangularity. It selects one lift of every line as
well, since its slope and its point at $x=0$ determine it.
Thus $\TW(q)$ splits into $q^3$ disjoint copies of $W_4(q)$.
The copies themselves need not be connected.

There is an important distinction between the lengths eight and
twelve. Yang, Sun and Zhang~\cite[Theorem~1(3)]{YSZ} show that
$W_4(q)$ has girth eight and that each edge lies on $(q-1)^3$
eight-cycles. For twelve-cycles, existence in odd characteristic
is among the results of Wang, Lazebnik and Thomason~\cite[Theorem~1]{WLT}.
We give an elementary count through a fixed edge in every
characteristic. This settles the remaining case of
Theorem~\ref{thm:count} and gives a comparison for odd $q$.

Fix an edge of $W_4(q)$ and traverse it from point to line. Let $x_i$ be the
successive abscissae and let $b_i$ be the changes of slope at
these points, with $0\le i<6$. The initial $x_0$ and the first
outgoing slope are fixed. A twelve-cycle amounts to a choice of
these data with $b_i\ne0$, cyclically consecutive abscissae
distinct and
\[
                       \sum_{i=0}^5 b_i x_i^j=0
                                  \qquad(0\le j\le4).
\]
Indeed, these equations are necessary and sufficient for the
first five line coordinates to return to their initial values
by \eqref{eq:diff}. To reconstruct the walk, take the steps at
$x_1,\ldots,x_5,x_0$ in that order. It is simple since $12<16$.
The prescribed first edge fixes the direction, so there is no
factor of two.

With at most five different abscissae, the changes must sum to
zero separately at each value by the Vandermonde argument of
Lemma~\ref{lem:girth}. Each value must occur at least twice, and
adjacent values differ. This leaves exactly two or three distinct
values in this case.
\begin{itemize}
\item With two values they alternate. There are $q-1$ choices for
the second value. Each triple of nonzero changes with sum zero
can be chosen in $(q-1)(q-2)$ ways.
\item With three values each occurs twice. There are
$\binom{q-1}{2}$ choices of the other values. Calling $x_0$
zero and the next value one just for this list, the words are
\[
            010212,\quad012012,\quad012021,\quad012102.
\]
Either of the other values can play the role of one. Each word
admits $(q-1)^3$ choices of changes.
\end{itemize}
It remains to count the words with six distinct values.
The other abscissae can now be chosen in
$(q-1)(q-2)(q-3)(q-4)(q-5)$ ways. The coefficient matrix has a
one-dimensional kernel. Each nonzero vector in it has full
support, since any five columns are independent. This gives
$q-1$ choices of changes per word.

Adding the three contributions gives the number through an edge of
$W_4(q)$,
\[
 \begin{aligned}
 L(q)&=(q-1)^3(q-2)^2+4(q-1)^4(q-2)\\
     &\hspace{1em}+(q-1)^2(q-2)(q-3)(q-4)(q-5)\\
     &=(q-1)^2(q-2)(q^3-7q^2+36q-54).
 \end{aligned}
\]
This is the last expression in Theorem~\ref{thm:count}.

The polynomial $L(q)$ can also be recovered from the known
spectrum of $W_4(q)$~\cite[Theorem~2.1 and Proposition~2.4]{CLL}.
Indeed, for the matrix $B$ of nonbacktracking steps on directed
edges, the Ihara--Bass determinant formula~\cite{Bass} gives
\[
 \operatorname{tr} B^{12}
   =2(q^6-2q^5)+\sum_{\lambda} S_{12}(\lambda),
 \quad S_0=2,\quad S_1=\lambda,\quad
 S_j=\lambda S_{j-1}-(q-1)S_{j-2},
\]
where the adjacency eigenvalues are counted with multiplicities.
The trace is $2q^6 L(q)$ since the girth is eight. The accompanying
scripts check the spectral substitution. In odd characteristic
Section~\ref{sec:odd} classifies the hexagons whose lifts close. We next
compare that count with $L(q)$ at each edge.

\subsection{Why the count is uniform}\label{sec:action}

In odd characteristic we counted all twelve-cycles together.
It remains to prove that each edge occurs equally often.
Terlep and Williford~\cite{TW} report transitivity on three-edge
paths. Here is a direct proof of edge transitivity in our
coordinates, valid also in the exceptional characteristics.

Write a point as $(P,Z)$ with $P=(x,y)$. For the next calculation
put the entries of $\Psi$ in the order $A,B,E,C,G,H$ to form $Z$.
Write $\Omega(P,Q)$ for the increment of $Z$ in
\eqref{eq:difference}, in the same order. Thus the multipliers
of the corresponding entries of $\ms$ are now $1,1,2,1,2,6$.
Keeping these factors lets us work over every field.

We want to lift the shear and translation
$\gamma(x,y)=(x+a,y+b+\mu x)$. First consider a closed polygon.
Translation by $(a,b)$, with $r=\ell(a,b)$, sends the sums of
Lemma~\ref{lem:affine} to
\[
     \Mom_0,\qquad \Mom_1+3r\Mom_0,\qquad
     \Mom_2+4r\Mom_1+6r^2\Mom_0.
\]
These coefficients include the change in $W$. For example,
translating the arguments of $h_1$ gives $2r\Mom_0$ and the
telescoping identity there contributes a further $r\Mom_0$.
First substituting $y+\mu x$ for $y$, then applying the translation
rule, gives
\[
 \sum_{PQ}\Omega(\gamma P,\gamma Q)=M_\gamma\sum_{PQ}\Omega(P,Q),
 \qquad
 M_\gamma=
 \begin{pmatrix}
 1&0&0&0&0&0\\
 3a&1&0&0&0&0\\
 6b&2\mu&1&0&0&0\\
 6a^2&4a&0&1&0&0\\
 24ab&8(b+a\mu)&4a&4\mu&1&0\\
 36b^2&24b\mu&12b&6\mu^2&3\mu&1
 \end{pmatrix}.
\]
The matrix is triangular with diagonal one. In characteristic
three the first five entries transform among themselves.
In characteristic two the same is true of entries $1,2,4$.

To pass from sums to one side, apply the identity to the oriented
triangle $(0,P,Q)$. The two sides through $0$ contribute zero
before transformation. With $B_\gamma(P)=\Omega(\gamma 0,\gamma P)$
and $\Omega(Q,P)=-\Omega(P,Q)$, this gives
\begin{equation}\label{eq:liftidentity}
 \Omega(\gamma P,\gamma Q)=M_\gamma\Omega(P,Q)
                              +B_\gamma(Q)-B_\gamma(P).
\end{equation}
This polynomial identity also holds for a degenerate triangle.

For any constant vector $w\in k^6$ the point map
\[
       (P,Z)\longmapsto
       (\gamma P,M_\gamma Z+B_\gamma(P)+w)
\]
is a bijection. Each line is determined by its slope and its point
at $x=0$. Its image lies on the line of slope $m+\mu$ through
the image of that point by \eqref{eq:liftidentity}. It fills this
line since $x+a$ runs through the field. Conversely, a target
line determines the old slope by subtracting $\mu$, and its point
at $x=a$ determines the old point at $x=0$ by the inverse point
map. This gives a bijection on lines and preserves incidence in
both directions.

The parameter $\mu$ can prescribe the image slope. We can then
choose $a,b$ to prescribe the image plane point and $w$ to
prescribe its last six coordinates. This proves transitivity on
edges. Dividing twelve times the cycle count by $q^9$ gives the
number through each edge, completing Theorem~\ref{thm:count}.

This also measures the effect of the last three equations of
\eqref{eq:inc}. A twelve-cycle of $W_4(q)$ lifts from a given
edge precisely when its remaining three increments sum to zero.
The test is independent of the chosen lift. Conversely, a
twelve-cycle upstairs projects to a cyclically nonbacktracking
walk in $W_4(q)$, hence to a cycle since $12<16$. For $q>2$
the proportion of twelve-cycles through a given edge of $W_4(q)$
that lift to twelve-cycles is therefore $N_{12}(q)/L(q)$.
It is one for even $q$, asymptotic to $2/q^2$ in characteristic
three and asymptotic to $1/q^2$ in characteristics at least five.

\section{Which vertices are connected?}\label{sec:components}

To count components, we can forget the requirement that a walk
be simple. We first determine how far a walk can move in the
Wenger graph. We then show how to change the three remaining
coordinates while returning to the same Wenger vertex.

\begin{proof}[Proof of Theorem~\ref{thm:components}]
By Lazebnik and Viglione~\cite[Theorem~1(3)]{LV}, the number of
components of $W_4(q)$ is $q^{\max\{0,5-q\}}$. Here is a short
way to see the count in the present coordinates. A step between
lines adds an arbitrary multiple of $(1,x,x^2,x^3,x^4)$ by
\eqref{eq:diff}. We may choose $x$ afresh at every step.
Consequently the reachable lines form a coset of the span of
these vectors. Its dimension is $\min(q,5)$ by Vandermonde.
Every point is on a line.

Fix a component of $W_4(q)$ and one point in it. By the edge
transitivity just proved we may work over the zero point of
$W_4(q)$. Indeed the formulas of Section~\ref{sec:action}
induce a map on $W_4(q)$, since the increments for $A,B,C$ and
the transformed coordinates in these three positions use only
the first five point coordinates. The induced point map is
triangular and invertible, and the slope changes by a constant,
so the induced map on lines is also bijective. Each component
upstairs meets
the fibre over our point by path lifting.

The last three entries of $\Psi$ identify this fibre with
$\F_q^3$. Each entry whose multiplier in \eqref{eq:difference}
is zero is fixed along every walk. We claim that the other
entries can be varied independently. This is immediate in
characteristic two, where all three entries are fixed.

Suppose now that $p$ is odd. Traverse the plane triangle
\[
             (0,0),\quad (x,0),\quad (-x,t),\quad (0,0),
             \qquad x\ne0 .
\]
Its sides are nonvertical. A lift need not close, but its endpoint
differs from the starting point in the six $\Psi$-coordinates by
\[
             T_x(t)=(xt,0,x^3t,2xt^2,-2x^2t^2,6xt^3).
\]
These displacements add under concatenation, since they do not
depend on the initial fibre coordinates. Reversal gives negatives.
The sum $T_x(1)+T_x(-1)$ has first three entries zero and last
three entries $(4x,-4x^2,0)$. Thus the walk returns to the same
Wenger point. Combining the sums for $x$ and $-x$ gives
\[
                  (8x,0,0),\qquad (0,-8x^2,0).
\]
These generate both coordinate axes additively. For the second,
use $(x+1)^2-(x-1)^2=4x$, allowing the zero displacement.
Finally
\[
 T_x(2)-3T_x(1)-T_x(-1)=(0,0,0,0,0,36x)
\]
supplies the last axis when $p\ge5$. The claim follows.

Each Wenger component thus gives exactly $q^{z_p}$ components
upstairs, one for each choice of the fixed entries. Multiplying
by the Wenger count proves the formula and the connectivity
criterion.
\end{proof}

For example, the fields of orders $2,3,4$ give $64,27,256$
components respectively. In the last case the $4^3$ copies of
$W_4(4)$ each have four components.

\section*{Verification and disclosure}

The arguments above require no computer calculation. The
\href{https://github.com/king-tero/terlep-williford-fourteen-cycles}{accompanying project}
uses Lean 4.34.1 and Mathlib. It proves the planar obstruction,
Theorems~\ref{thm:main}--\ref{thm:components} and edge transitivity
from the seven equations. In the enumeration, a cycle through a fixed
edge is an injective map of the twelve-cycle with its first two
vertices prescribed. Unrooted cycles are counted as distinct sets
of edges. For connectivity, the formal proof calculates the
reachable changes of all six coordinates directly, including the
small fields, so it needs no external result on Wenger graphs.

The repository pairs statements with their Lean declarations.
The literature comparisons and the spectral check for $W_4(q)$
are separate from the formal proofs. Scripts also verify polynomial
identities and enumerate cycles from the incidence equations over
small fields, including $\F_4,\F_8$ and $\F_9$.

\medskip
\noindent The author used AI in the research, Lean formalization, verification and writing of this work.

\end{document}